\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Counterexamples to Erdos Problem 1075}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathcal Z}

\title{Counterexamples to Erd\H{o}s Problem 1075}
\author{Qiyuan Gu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Erd\H{o}s conjectured that, for every fixed \(r\ge3\), there is a constant
\(c_r>r^{-r}\) such that, for every \(\varepsilon>0\), every
sufficiently large \(r\)-uniform hypergraph on \(N\) vertices with
at least \((1+\varepsilon)(N/r)^r\) edges contains
a subgraph on \(m\to\infty\) vertices with at least \(c_rm^r\) edges.
We give counterexamples for every \(r\ge5\). Consequently \(r!/r^r\) is
the smallest non-jump for \(r\)-uniform hypergraphs for every \(r\ge5\).
The counterexamples come from explicit \(5\)-uniform hypergraphs \(G_n\)
whose Lagrangians satisfy
\[
 5^{-5}\left(1+\frac1{4(3n)^{3}}\right)
 \le\lambda(G_n)\le5^{-5}+\frac1{4!n}.
\]
Blow-ups of \(G_n\) give the counterexamples for \(r=5\), and adjoining
\(r-5\) new vertices to every edge gives them for every \(r\ge6\).
The proof is formalized in Lean 4.
\end{abstract}

\section{Introduction}

All hypergraphs in this paper are finite and simple. For a hypergraph
\(H\), write \(v(H)=|V(H)|\), \(e(H)=|E(H)|\), and let \(H[S]\)
denote the subgraph induced by \(S\subseteq V(H)\).

Erd\H{o}s proved that, for every fixed \(r\ge2\) and \(\varepsilon>0\),
an \(r\)-uniform hypergraph on \(N\) vertices with at least
\(\varepsilon N^r\) edges contains a complete \(r\)-partite
\(r\)-uniform hypergraph with equal part sizes tending to infinity
with \(N\) \cite{Erdos64}. In particular, it contains a subgraph
on \(m\to\infty\) vertices with \((m/r)^r\) edges.
Erd\H{o}s subsequently conjectured that, for each fixed \(r\ge3\),
there is a constant \(c_r>r^{-r}\) such that, for every
\(\varepsilon>0\) and all sufficiently large \(N\), the assumption
\[
 e(H)\ge(1+\varepsilon)(N/r)^r
\]
forces a subgraph on \(m=m(N)\to\infty\) vertices with at least
\(c_rm^r\) edges \cite[p.~80]{Erdos74}.
This is Problem~1075 on Bloom's Erd\H{o}s Problems website \cite{Bloom}.

Let \(d(H)=e(H)/\binom{v(H)}r\) denote the density of an \(r\)-uniform
hypergraph (\(r\)-graph) \(H\). A number
\(\alpha\in[0,1)\) is a \emph{jump} for \(r\)-graphs if there is a
\(c>0\) such that, for every \(\varepsilon>0\) and integer \(m\ge r\),
all sufficiently large \(r\)-graphs of density at least
\(\alpha+\varepsilon\) contain an \(m\)-vertex subgraph of density
at least \(\alpha+c\); otherwise it is a \emph{non-jump}
\cite{FranklRodl84}. An edge count of \((N/r)^r\) corresponds
asymptotically to the density
\(\alpha_r=r!/r^r\). Erd\H{o}s proved that every number in
\([0,\alpha_r)\) is a jump for \(r\)-graphs \cite{Erdos71}, and
in this language Problem~1075 states that \(\alpha_r\) itself is a jump.
Frankl and R\"odl disproved Erd\H{o}s's jumping constant conjecture,
that every number in \([0,1)\) is a jump, by
constructing non-jumps for every \(r\ge3\)
\cite[Theorem~1.2]{FranklRodl84}.
Frankl, Peng, R\"odl and Talbot later showed that
\((5/2)r!/r^r\) is a non-jump for every \(r\ge3\) \cite{FPRT07},
and Peng proved that if \(c\,r!/r^r\) is a non-jump for \(r\)-graphs,
then \(c\,p!/p^p\) is a non-jump for \(p\)-graphs for every \(p\ge r\)
\cite[Theorem~1]{Peng09}. Yan and Peng
proved that \(12/25\) is a non-jump for \(3\)-graphs, which gives the
non-jump \((54/25)r!/r^r\) for every \(r\ge3\) \cite{YanPeng23}.

For \(r\ge4\), Shaw proved that \(2r!/r^r\) is a non-jump and that it is
the smallest non-jump obtainable from his finite-pattern formulation of
the Frankl--R\"odl method \cite[Theorems~4.3 and~4.4(ii)]{Shaw26}.
For \(r\ge5\) we show that \(\alpha_r\) itself, half of this value,
is a non-jump, and hence the smallest one.
For \(r=3\), the smallest non-jump obtainable from that formulation is
\(6(5\sqrt5-2)/121\) \cite[Theorem~4.4(i)]{Shaw26}, and
Liu and Mubayi subsequently proved that the smaller number \(4/9\) is a
non-jump for \(3\)-graphs \cite{LiuMubayi26}. Also for \(r=3\),
Baber and Talbot used flag algebras to find intervals of jumps above
\(2/9\), the first beginning at \(0.2299\) \cite{BaberTalbot11}.

\begin{theorem}\label{thm:main}
For every \(\gamma>5^{-5}\), there is an \(\varepsilon>0\) and
there are arbitrarily large \(5\)-uniform hypergraphs \(H\) such that
\[
 e(H)\ge(1+\varepsilon)\bigl(v(H)/5\bigr)^{5},
 \qquad
 e(H[S])<\gamma|S|^{5}
 \quad\text{for every nonempty }S\subseteq V(H).
\]
\end{theorem}

Taking \(5^{-5}<\gamma<c_{5}\) in Theorem~\ref{thm:main} shows that
no constant \(c_{5}>5^{-5}\) has the property required in Problem~1075.
In particular, \(5!/5^{5}\) is a non-jump for \(5\)-graphs.
Corollary~\ref{cor:all-r} extends both statements to every \(r\ge5\).

The proof uses explicit hypergraphs whose Lagrangians exceed \(5^{-5}\)
and converge to it. Recall that the Lagrangian of an \(r\)-uniform
hypergraph \(H\) is
\begin{equation}\label{eq:lagrangian}
 \lambda(H)=\max_{\substack{x_v\ge0\\\sum_vx_v=1}}P_H(x),
 \qquad
 P_H(x)=\sum_{e\in E(H)}\prod_{v\in e}x_v;
\end{equation}
see \cite[Section~2]{FranklRodl84} and also
\cite{MotzkinStraus65,Keevash11}.

\begin{proposition}\label{prop:sequence}
For every integer \(n\ge2\), the \(5\)-uniform hypergraph \(G_n\)
defined in Section~\ref{sec:construction} has \(2n+7\) vertices and
satisfies
\begin{equation}\label{eq:bounds}
 5^{-5}\left(1+\frac1{4(3n)^{3}}\right)
 \le\lambda(G_n)\le5^{-5}+\frac1{4!n}.
\end{equation}
\end{proposition}

The hypergraph \(G_n\) is built from two \(3\)-uniform hypergraphs whose
vertices are indexed cyclically by \(\mathbb Z/n\mathbb Z\), together with
one further edge. The lower bound in \eqref{eq:bounds} is given by an
explicit weighting. For the upper bound we delete a vertex of weight at
most \(1/n\). The edges through this vertex have total weight at most
\(1/(4!n)\), and the remaining hypergraph is contained in a hypergraph
\(T_n\) in which the cyclic order of the indices is replaced by a linear
one. Lemma~\ref{lem:TL} shows that \(\lambda(T_L)=5^{-5}\) for every
\(L\ge1\); the main step in its proof is the inequality of
Lemma~\ref{lem:cubic} for the polynomials of the two \(3\)-uniform
hypergraphs.

\section{The hypergraphs \texorpdfstring{\(G_n\)}{G\_n}}\label{sec:construction}

Fix \(n\ge2\). Take pairwise distinct vertices
\[
 A_i,B_i\quad(i\in\mathbb Z/n\mathbb Z),\qquad C,U,V,
 \qquad W,\qquad D_1,D_2,D_3.
\]
Put \(\Z=\{D_1,D_2,D_3\}\).
On the vertex set \(\{A_i,B_i:i\in\mathbb Z/n\mathbb Z\}\cup
\{C\}\cup\Z\), define two \(3\)-uniform hypergraphs by
\begin{align*}
 E(H_1)&=\bigcup_i
 \bigl\{\{A_i,X,Y\}:X\in\{B_i,C\},\
 Y\in\{B_j:j\ne i\}\cup\Z\bigr\},\\
 E(H_2)&=\bigcup_i
 \bigl\{\{B_i,X,Y\}:X\in\{A_{i+1},C\},\
 Y\in\{A_j:j\ne i+1\}\cup\Z\bigr\}.
\end{align*}
All subscripts are read modulo \(n\). Define
\begin{equation}\label{eq:edges}
 \begin{split}
 E(G_n)={}&\bigl\{\{W,U\}\cup e:e\in E(H_1)\bigr\}\\
 &\cup\bigl\{\{W,V\}\cup e:e\in E(H_2)\bigr\}
 \cup\bigl\{\{U,V\}\cup\Z\bigr\}.
 \end{split}
\end{equation}
In the definition of \(H_1\), distinct triples \((i,X,Y)\) give distinct
edges, since each edge contains exactly one of the vertices \(A_i\), and
\(X\) and \(Y\) range over disjoint sets; the same holds for \(H_2\).
The three families in \eqref{eq:edges} are pairwise disjoint, since their
members meet \(\{U,V\}\) in \(\{U\}\), \(\{V\}\) and \(\{U,V\}\),
respectively.

We denote the weight of each vertex by the corresponding lower-case
letter, and write
\[
 A=\sum_i a_i,\qquad B=\sum_i b_i,\qquad
 D=\sum_{j=1}^{3}d_j.
\]
The polynomials of \(H_1\), \(H_2\) and \(G_n\) are then
\begin{align}
 P_1&=\sum_i a_i(b_i+c)(B-b_i+D),\label{eq:p1}\\
 P_2&=\sum_i b_i(a_{i+1}+c)(A-a_{i+1}+D),\label{eq:p2}\\
 P_{G_n}&=w(uP_1+vP_2)+uv\prod_{j=1}^{3}d_j.
 \label{eq:polynomial}
\end{align}

\begin{lemma}\label{lem:lower}
The lower bound in \eqref{eq:bounds} holds.
\end{lemma}

\begin{proof}
Take the weights
\begin{equation}\label{eq:weights}
 \begin{gathered}
 w=\frac1{5},\qquad u=v=\frac1{10},\qquad
 a_i=b_i=\frac1{5n},\\
 d_j=\frac1{15n},\qquad c=\frac{n-1}{5n}.
 \end{gathered}
\end{equation}
Their sum is one. Moreover,
\[
 A=B=c+D=\frac1{5},\qquad
 b_i+c=B-b_i+D=a_{i+1}+c=A-a_{i+1}+D=\frac1{5}.
\]
Thus \(P_1=P_2=5^{-3}\). The first term in
\eqref{eq:polynomial} is \(5^{-5}\), and the second is
\[
 \frac1{100(15n)^{3}}
 =\frac{5^{-5}}{4(3n)^{3}}.\qedhere
\]
\end{proof}

\section{The hypergraphs \texorpdfstring{\(T_L\)}{T\_L}}\label{sec:TL}

We begin with an inequality for finite sequences.

\begin{lemma}\label{lem:sequence}
Let \(N\ge1\), and let \(x_0,\ldots,x_N\) be nonnegative real numbers
such that \(x_N=0\) and \(\sum_{i=0}^{N-1}x_i\ge1/2\). Then
\begin{equation}\label{eq:sequence}
 \sum_{i=0}^{N-1}x_i(1-x_{i+1})^2\ge\frac29.
\end{equation}
\end{lemma}

\begin{proof}
Define
\[
 \psi(x)=
 \begin{cases}
 x-x^2/2,&0\le x\le1,\\
 1/2,&x>1.
 \end{cases}
\]
For all \(x,y\ge0\),
\begin{equation}\label{eq:psi-step}
 \psi(x)-\psi(y)\le x(1-y)^2.
\end{equation}
For \(x,y\le1\), this follows from the identity
\[
 x(1-y)^2-\psi(x)+\psi(y)
 =\frac{(x-2y+y^2)^2+y(1-y)^2(2-y)}2\ge0.
\]
If \(y\ge1\), the left side of \eqref{eq:psi-step} is
nonpositive. If \(x>1>y\), it equals \((1-y)^2/2\), so the
inequality holds in this case as well.

If some \(x_j\ge1/3\), summing \eqref{eq:psi-step} from
\(j\) to \(N-1\) gives
\[
 \sum_{i=0}^{N-1}x_i(1-x_{i+1})^2
 \ge\psi(x_j)-\psi(0)\ge\frac5{18}>\frac29.
\]
Otherwise every \(x_i<1/3\), and the sum is at least
\(\frac49\sum_{i=0}^{N-1}x_i\ge2/9\).
\end{proof}

\begin{lemma}\label{lem:cubic}
Let \(L\ge1\), and let \(a_1,\ldots,a_L,b_1,\ldots,b_L,c,D\)
be nonnegative numbers. Put
\[
 A=\sum_{i=1}^L a_i,\qquad B=\sum_{i=1}^L b_i,
 \qquad a_{L+1}=0,
\]
and suppose that \(A+B+c+D=1\). Define
\[
 P_1=\sum_{i=1}^L a_i(b_i+c)(B-b_i+D),\qquad
 P_2=\sum_{i=1}^L b_i(a_{i+1}+c)(A-a_{i+1}+D).
\]
Then, for every \(s\in[0,1]\),
\begin{equation}\label{eq:cubic}
 sP_1+(1-s)P_2\le\frac1{27}-\frac{s(1-s)D^3}{10}.
\end{equation}
\end{lemma}

\begin{proof}
Set
\[
 \delta_A=A-\frac13,\qquad\delta_B=B-\frac13,
 \qquad S=|\delta_A|+|\delta_B|,
\]
and
\[
 \alpha=\frac{A+D-c}{2}=D+\delta_A+\frac{\delta_B}{2},
 \qquad
 \beta=\frac{B+D-c}{2}=D+\frac{\delta_A}{2}+\delta_B.
\]
Completing the square gives
\begin{align}
 P_1&=\frac{A(1-A)^2}{4}-\sum_i a_i(b_i-\beta)^2,
 \label{eq:square1}\\
 P_2&=\frac{B(1-B)^2}{4}-\sum_i b_i(a_{i+1}-\alpha)^2.
 \label{eq:square2}
\end{align}
Write
\[
 E=s\sum_i a_i(b_i-\beta)^2
 +(1-s)\sum_i b_i(a_{i+1}-\alpha)^2,
 \qquad
 \Delta=\frac1{27}-sP_1-(1-s)P_2.
\]
The identity
\[
 \Delta=\frac{s\delta_A^2(4/3-A)}4
 +\frac{(1-s)\delta_B^2(4/3-B)}4+E
\]
and the bounds \(A,B\le1-D\), \(D\le1\) imply
\[
 \Delta\ge\frac D3\bigl(s\delta_A^2+(1-s)\delta_B^2\bigr)+E.
\]
Indeed, \((4/3-A)/4\ge(1/3+D)/4\ge D/3\), and similarly for
\(B\). By the Cauchy--Schwarz inequality,
\(s\delta_A^2+(1-s)\delta_B^2\ge s(1-s)S^2\), and therefore
\begin{equation}\label{eq:delta}
 \Delta\ge\frac{s(1-s)DS^2}{3}+E.
\end{equation}

If \(S\ge11D/20\), then
\[
 \Delta\ge\frac{121}{1200}s(1-s)D^3
 \ge\frac{s(1-s)D^3}{10},
\]
as required.
Suppose therefore that \(S<11D/20\); in particular \(D>0\). Since
\(D\le1/3+S\), we have
\[
 D\le\frac{20}{27},\qquad
 A+B\ge\frac23-S\ge\frac7{27}>\frac14,
 \qquad 0<D-S\le\alpha,\beta\le\frac12.
\]
Apply Lemma~\ref{lem:sequence} to the sequence
\[
 \frac{a_1}{\alpha},\frac{b_1}{\beta},\ldots,
 \frac{a_L}{\alpha},\frac{b_L}{\beta},0.
\]
Its sum is \(A/\alpha+B/\beta\ge2(A+B)>1/2\).
Each pair of consecutive terms \(x,y\) of this sequence corresponds to
a summand of \(E\), equal to
\(s\alpha\beta^2x(1-y)^2\) or
\((1-s)\beta\alpha^2x(1-y)^2\). Consequently
\begin{equation}\label{eq:E}
 E\ge\frac29\min\{s\alpha\beta^2,(1-s)\beta\alpha^2\}
 \ge\frac29s(1-s)(D-S)^3.
\end{equation}

For all \(S,m\ge0\) we have
\begin{equation}\label{eq:Sm}
 \frac{(S+m)S^2}{3}+\frac{2m^3}{9}\ge\frac{(S+m)^3}{10}.
\end{equation}
Indeed, \(90\) times the difference of the two sides equals
\begin{align*}
 &21S^3+3S^2m-27Sm^2+11m^3\\
 &\quad=21\left(S-\frac{3m}{5}\right)^2\left(S+\frac{6m}{5}\right)
 +3m\left(S-\frac{18m}{25}\right)^2+\frac{233m^3}{625}\ge0.
\end{align*}
Taking \(m=D-S\) in \eqref{eq:Sm} and using
\eqref{eq:delta}--\eqref{eq:E} proves \eqref{eq:cubic}.
\end{proof}

For \(L\ge1\), let \(T_L\) be the \(5\)-uniform hypergraph on the vertices
\(A_i\), \(B_i\) (\(1\le i\le L\)), \(C\), \(U\), \(V\), \(W\), \(D_1\),
\(D_2\), \(D_3\) whose edge set is given by the right-hand side of
\eqref{eq:edges}, where \(H_1\) and \(H_2\) now have the edge sets
\begin{align*}
 E(H_1)&=\bigcup_{i=1}^{L}
 \bigl\{\{A_i,X,Y\}:X\in\{B_i,C\},\
 Y\in\{B_j:j\ne i\}\cup\Z\bigr\},\\
 E(H_2)&=\bigcup_{i=1}^{L-1}
 \bigl\{\{B_i,X,Y\}:X\in\{A_{i+1},C\},\
 Y\in\{A_j:j\ne i+1\}\cup\Z\bigr\}\\
 &\qquad\cup\bigl\{\{B_L,C,Y\}:Y\in\{A_1,\ldots,A_L\}\cup\Z\bigr\}.
\end{align*}
Here the subscripts are integers in \(\{1,\ldots,L\}\) and are not
reduced modulo \(L\). The polynomial of \(T_L\) is
\[
 P_{T_L}=w(uP_1+vP_2)+uv\prod_{j=1}^{3}d_j,
\]
with \(P_1\) and \(P_2\) as in Lemma~\ref{lem:cubic} and
\(D=d_1+d_2+d_3\).

\begin{lemma}\label{lem:TL}
For every \(L\ge1\), we have \(\lambda(T_L)=5^{-5}\).
\end{lemma}

\begin{proof}
The lower bound follows by assigning weight \(1/5\) to the vertices
of any one edge and zero elsewhere. For the upper bound, take
nonnegative vertex weights summing to one, and put
\[
 h=w,\qquad q=u+v,\qquad t=A+B+c+D.
\]
Thus \(h+q+t=1\). If \(q=0\) or \(t=0\), then \(P_{T_L}=0\).
Otherwise put
\[
 s=u/q,\qquad d=D/t,\qquad z=s(1-s)d^3\in[0,1/4].
\]
Applying Lemma~\ref{lem:cubic} with \(a_i,b_i,c,D\) replaced by
\(a_i/t,b_i/t,c/t,D/t\), and multiplying by \(qt^3\), gives
\[
 uP_1+vP_2\le qt^3\left(\frac1{27}-\frac z{10}\right).
\]
The arithmetic--geometric mean inequality now yields
\begin{equation}\label{eq:TL-first}
 P_{T_L}\le
 hqt^3
       \left(\frac1{27}-\frac z{10}\right)
 +q^2s(1-s)\left(\frac{td}{3}\right)^3.
\end{equation}
Also,
\begin{equation}\label{eq:amgm}
 \frac{qt^3}{27}\le\left(\frac{q+t}{4}\right)^4,
 \qquad
 \frac{q^2t^{3}}{3^{3}}\le4\left(\frac{q+t}{5}\right)^5.
\end{equation}
Define
\[
 F(h)=\frac{3125}{256}h(1-h)^4.
\]
We have \(F(h)\le1\), with equality at \(h=1/5\).
Since \(1-27z/10>0\), we may substitute \eqref{eq:amgm}
into \eqref{eq:TL-first}. We get
\begin{align}
 \frac{P_{T_L}}{5^{-5}}
 &\le F(h)\left(1-\frac{27}{10}z\right)
        +4s(1-s)d^{3}(1-h)^5\notag\\
 &=F(h)+z\left[4(1-h)^5-\frac{27}{10}F(h)\right].
 \label{eq:TL-ratio}
\end{align}

Since \(0\le4z\le1\), the last expression in \eqref{eq:TL-ratio} is
the convex combination
\[
 (1-4z)F(h)+4z\left[\left(1-\frac{27}{40}\right)F(h)+(1-h)^5\right].
\]
As \(F(h)\le1\), it suffices to prove
\begin{equation}\label{eq:F}
 \left(1-\frac{27}{40}\right)F(h)+(1-h)^5\le1
 \qquad(0\le h\le1).
\end{equation}
Since \((1-27/40)(3125/256)=8125/2048<5\), the binomial
expansion gives
\[
 \left(1-\frac{27}{40}\right)F(h)+(1-h)^5
 \le5h(1-h)^4+(1-h)^5
 \le\bigl(h+(1-h)\bigr)^5=1.
\]
This proves the upper bound.
\end{proof}

\section{Proofs of the main results}\label{sec:proofs}

\begin{proof}[Proof of Proposition~\ref{prop:sequence}]
The lower bound was proved in Lemma~\ref{lem:lower}.
For the upper bound, take any nonnegative weights on \(V(G_n)\)
summing to one. Choose an index \(k\) with
\[
 a_k\le\frac{A}{n}\le\frac1n.
\]
After deleting \(A_k\), put \(a'_1=a'_{n+1}=0\),
\(a'_j=a_{k+j-1}\) for \(2\le j\le n\), and
\(b'_j=b_{k+j-1}\) for \(1\le j\le n\), with indices modulo \(n\).
Writing \(A'=\sum_j a'_j\), \(B'=\sum_j b'_j\),
the remaining polynomial is
\begin{align}
 P_{G_n-\{A_k\}}
 ={}&wu\sum_{j=1}^{n}
 a'_j(b'_j+c)(B'-b'_j+D) \notag\\
 &+wv\sum_{j=1}^{n}
 b'_j(a'_{j+1}+c)(A'-a'_{j+1}+D)
 +uv\prod_{\ell=1}^{3}d_\ell \notag\\
 ={}&P_{T_n}\big|_{a'_1=0}.
 \label{eq:deletion-identity}
\end{align}
By Lemma~\ref{lem:TL} and homogeneity, the edges that remain
therefore have total weight at most
\[
 5^{-5}(1-a_k)^{5}\le5^{-5}.
\]

For any \(5\)-uniform hypergraph \(H\), any vertex \(v\) of \(H\), and
any nonnegative weights summing to one,
\begin{equation}\label{eq:derivative}
 \frac{\partial P_H}{\partial x_v}
 \le\sum_{\substack{S\subseteq V(H)\setminus\{v\}\\|S|=4}}
        \prod_{w\in S}x_w
 \le\frac{(\sum_{w\ne v}x_w)^{4}}{4!}
 \le\frac1{4!},
\end{equation}
since each product of four distinct weights occurs \(4!\) times in the
expansion of \((\sum_{w\ne v}x_w)^{4}\) and the other terms of the
expansion are nonnegative.
The deleted edges consequently have total weight at most
\[
 a_k\frac{\partial P_{G_n}}{\partial a_k}
 \le\frac{a_k}{4!}\le\frac1{4!n}.
\]
This proves \eqref{eq:bounds}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix \(\gamma>5^{-5}\), choose an integer \(n\ge2\) such that
\[
 5^{-5}+\frac1{4!n}<\gamma,
\]
and set
\[
 \varepsilon=\frac1{4(3n)^{3}}.
\]
For each positive integer \(M\), let \(B_{n,M}\) be the blow-up of
\(G_n\) in which each vertex is replaced by a class of new vertices and
each edge by all \(5\)-sets containing exactly one vertex from each of
its five classes, with the following class sizes:
\[
 \begin{array}{c|ccccc}
 \text{vertex}&W&U,V&A_i,B_i&C&D_j\\ \hline
 \text{class size}&6nM&3nM&6M&6(n-1)M&2M
 \end{array}.
\]
There are \(N=30nM\) vertices. The class sizes are proportional
to the weights in \eqref{eq:weights}, so the computation in the proof of
Lemma~\ref{lem:lower} gives
\begin{equation}\label{eq:blowup-count}
 e(B_{n,M})=\bigl[(6n)^{5}+72n^2\bigr]M^{5}
 =(1+\varepsilon)(N/5)^{5}.
\end{equation}

Let \(S\) be any nonempty set of \(m\) vertices of \(B_{n,M}\),
and let \(k_v\) be the number of its vertices in the class
corresponding to \(v\in V(G_n)\). Then
\[
 e(B_{n,M}[S])
 =\sum_{e\in E(G_n)}\prod_{v\in e}k_v
 =m^{5}P_{G_n}\bigl((k_v/m)_v\bigr)
 \le m^{5}\lambda(G_n)<\gamma m^{5}.
\]
Together with \eqref{eq:blowup-count} and \(M\to\infty\), this
proves the theorem.
\end{proof}

\begin{corollary}\label{cor:all-r}
For every integer \(r\ge5\) and every \(\gamma>r^{-r}\), there is an
\(\varepsilon>0\) and there are arbitrarily large \(r\)-uniform
hypergraphs \(H\) such that
\[
 e(H)\ge(1+\varepsilon)\bigl(v(H)/r\bigr)^r,
 \qquad
 e(H[S])<\gamma|S|^r
 \quad\text{for every nonempty }S\subseteq V(H).
\]
In particular, Problem~1075 fails for every \(r\ge5\).
\end{corollary}

\begin{proof}
The case \(r=5\) is Theorem~\ref{thm:main}, so let \(r\ge6\) and put
\(q=r-5\). Following Peng
\cite[proof of Theorem~1, p.~763]{Peng09}, for a
\(5\)-uniform hypergraph \(G\) let \(G^{+q}\) be the
\(r\)-uniform hypergraph obtained by adjoining the same set of
\(q\) new vertices to every edge. If the total weight on \(V(G)\) is
\(t\), then the arithmetic--geometric mean inequality gives
\[
 P_{G^{+q}}\le \lambda(G)t^{5}
 \left(\frac{1-t}{q}\right)^q.
\]
The right side is
maximized at \(t=5/r\), and equality is attained by taking an optimal
weighting of \(G\), scaled by \(5/r\), and weight \(1/r\) on each new
vertex. Hence
\begin{equation}\label{eq:adjoin}
 \lambda(G^{+q})=\frac{5^{5}}{r^r}\lambda(G).
\end{equation}
Applying \eqref{eq:adjoin} to \(G_n\) and using
Proposition~\ref{prop:sequence} gives
\[
 r^{-r}\left(1+\frac1{4(3n)^{3}}\right)
 \le \lambda(G_n^{+q})
 \le r^{-r}+\frac{5^{5}}{r^r4!n}.
\]
Choose \(n\) so that the upper bound is less than \(\gamma\).
For each positive integer \(M\), multiply every class size in the proof
of Theorem~\ref{thm:main} by \(5\), and give each of the \(q\) new
vertices a class of size \(30nM\). This defines a blow-up \(H\) of
\(G_n^{+q}\) with
\[
 \begin{split}
 N&=30nrM,\\
 e(H)&=5^5\bigl[(6n)^5+72n^2\bigr](30n)^{r-5}M^r
      =(1+\varepsilon)(N/r)^r,
 \end{split}
 \qquad \varepsilon=\frac1{4(3n)^3}.
\]
As in the proof of Theorem~\ref{thm:main},
\(e(H[S])\le\lambda(G_n^{+q})|S|^r<\gamma|S|^r\) for every nonempty
\(S\subseteq V(H)\). Letting \(M\to\infty\) proves the claim.
\end{proof}

\section*{Concluding remarks}

Together with Erd\H{o}s's theorem that every number below \(r!/r^r\)
is a jump \cite{Erdos71}, Corollary~\ref{cor:all-r} shows that
\(r!/r^r\) is the smallest non-jump for \(r\)-graphs for every
\(r\ge5\). Mubayi asked in correspondence what happens above this
value for \(r\ge5\): are all numbers in \([r!/r^r,1)\)
non-jumps, or do jumps occur above \(r!/r^r\)?

For \(r=3\), Liu and Mubayi conjecture that every number in
\([0,4/9)\) is a jump and every number in \([4/9,1)\) is a non-jump
\cite[Conjecture~1.2]{LiuMubayi26}.
If this conjecture holds, the smallest non-jump for \(3\)-graphs
is \(2\alpha_3\), whereas for every \(r\ge5\)
it is \(\alpha_r\). Whether \(\alpha_r\) is a jump is not known for
\(r=3\) or \(r=4\).

\section*{Formalization}

A Lean 4 formalization of Corollary~\ref{cor:all-r}, built on Mathlib,
is available at \url{https://doi.org/10.5281/zenodo.22667633}.

\section*{Use of generative AI}

GPT-6 Astra proposed the construction and the Lagrangian bounds,
drafted the manu\-script, and generated the Lean formalization.
The author checked the arguments, completed the final manuscript, and takes
full responsibility for the content.

\end{document}